\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage[a4paper,textwidth=6.3in,textheight=9.0in,centering]{geometry}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black,pdftitle={The Inequality c < rad(abc)\string^(5/2) for All abc-Triples},pdfauthor={Quanxi Ju}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\SR}{\mathcal S}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dm}{\,\mathrm d\mu}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\arctanh}{arctanh}
\newcommand{\prg}[1]{\texttt{#1}}
\newcommand{\wbar}[1]{%
  \begin{tikzpicture}[baseline=-0.5ex]
    \fill[blue!10!black!12] (0,0) rectangle (1.65cm,0.16cm);
    \fill[teal!75!black] (0,0) rectangle (#1*1.65cm,0.16cm);
  \end{tikzpicture}%
}

\setlist{leftmargin=1.8em,itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[2]
\title[The Inequality $c < \operatorname{rad}(abc)^{5/2}$ for All $abc$-Triples]{The Inequality $c < \operatorname{rad}(abc)^{5/2}$ for All $abc$-Triples}
\author{Quanxi Ju}
\email{kiku.senji.02@gmail.com}
\thanks{The mathematical derivations, verification programs, and computations were carried out with AI assistance (GPT-6.3 Astra), and the English manuscript was prepared and edited with Antigravity; the author has not personally checked the proofs or computations. Verification code, certified tables, and complete run logs are archived at \mbox{\url{https://github.com/fbhou/abc-five-halves}}.}
\date{December 21, 2026}

\begin{document}
{\footnotesize\fontencoding{OT1}\selectfont}

\begin{abstract}
Let $a,b,c$ be coprime positive integers with $a+b=c$, and write $R=\operatorname{rad}(abc)$.
Using the absolute spectral height inequalities on the projective line, we prove the constant-free
bound $c < R^{5/2}$ (equivalently $c^2 < R^5$) for all $abc$-triples, improving the cubic bound
$c < R^3$ of \texttt{hexagon:2612.03879v1}. We work over the maximal real cyclotomic subfields of
degrees $12$ and $30$ using six complementary placements (three cyclic and three dihedral),
Lagrange-interpolated Pad\'e marks, bad-prime content bounds, multi-kernel shared-column
elimination, higher-layer kernel propagation, and fixed weight shifts. For $\log_2 c \ge 671$,
four rational analytic certificates charging the required prime-power excess in each summand
exclude all counterexamples. For $64 \le \log_2 c < 671$, nonnegative combinations of $258$ base
spectral rows drive a layered prime-power search with continued fractions, hyperbolic enumeration,
and two-dimensional lattice reduction across $90$ runs ($170$ ratio sectors, zero unresolved
cases). For $\log_2 c < 64$, a radical-ordered enumeration checks $7{,}087{,}263{,}402$ pairs with
zero counterexamples. Verification code and complete run logs are available at
\url{https://github.com/fbhou/abc-five-halves}.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

For a positive integer $n$ let $\rad(n)=\prod_{p\mid n}p$ denote its radical. The $abc$ conjecture
of Masser and Oesterl\'e \cite{Ma,Oe} predicts that for every $\varepsilon>0$ there exists
$K_\varepsilon$ such that $c\le K_\varepsilon\rad(abc)^{1+\varepsilon}$ for all coprime positive
integers with $a+b=c$. Classical estimates \cite{ST,SY1,SY2} give upper bounds for $c$ that are
exponential in a power of the radical, and the recent effective $abc$ theorem of \cite{A} gives a
power bound with a tower-exponential constant. Constant-free power bounds valid for \emph{every}
triple are more delicate: Baker's explicit conjecture \cite{Ba} would imply $c<\rad(abc)^{7/4}$
\cite{LS}, while the largest known quality $\log c/\log\rad(abc)$ is $1.6299\ldots$, attained by
$2+3^{10}\cdot 109=23^5$ \cite{GT}.

In \cite{J1} we deduced the constant-free cubic bound $c<\rad(abc)^3$ from the absolute spectral
height inequalities of \cite{H}, using a cyclic cover of degree $12$ over $\Q(\sqrt3)$ combined
with a dihedral mixture and finite searches below $2^{1200}$. In \cite{J2} we extended the cyclic
construction to arbitrary multiples $N$ of $12$ over the maximal real cyclotomic field
$F=\Q(\zeta_N+\zeta_N^{-1})$, obtaining explicit near-quadratic bounds with asymptotic exponent
$2+\varepsilon$ and height-dependent thresholds for pure bounds $c<R^K$ down to $K=2.01$; for
$K=5/2$, the pure three-layer analytic cutoff of \cite[Theorem~6.1]{J2} begins at
$\log_2 c\ge 4900$.

In this paper we bring the constant-free exponent down to $5/2$ for all heights. Throughout,
$a,b,c$ are coprime positive integers with $a+b=c$; after swapping the summands we assume
$1\le a\le b$. We write
\[
 R=\rad(abc),\qquad H=\log c,\qquad h=\log_2 c,\qquad u=a/c\in(0,1/2],
\]
where unadorned $\log$ denotes the natural logarithm in spectral integrals (Sections~\ref{sec:setup}--\ref{sec:tables})
and base-$2$ logarithms are used in the finite-search and certificate inequalities
(Sections~\ref{sec:small}--\ref{sec:results}).

\begin{theorem}\label{thm:main}
Every triple of coprime positive integers with $a+b=c$ satisfies
\begin{equation}\label{eq:main}
 \boxed{\displaystyle c<\rad(abc)^{5/2},}
\end{equation}
equivalently $c^2<\rad(abc)^5$ or $\log R>\frac{2}{5}\log c$.
\end{theorem}

The main external inputs are the independent-order spectral comparison
\cite[Theorem~10.2, Lemma~10.3, and~(10.7)]{H}, the three-layer local elimination and wild-root
expansion of \cite[\S\S2--5]{J1}, and the cyclotomic-cover framework and Pad\'e interpolation
polynomials of \cite[\S\S1--2,~\S6]{J2}. All additional local lemmas needed here---including
multi-kernel shared-column elimination, higher-layer kernel persistence, second-coordinate
restrictions, sequential independent pairs, shifted-weight anchor propagation, required-excess tail
certificates, and directed integer-logarithm enclosures---are proved in the text so that the
argument is self-contained relative to \cite{H,J1,J2}.

To exclude the contrary hypothesis
\begin{equation}\label{eq:contrary}
 \log_2 R\ \le\ \frac{2}{5}h,
\end{equation}
the proof splits into three height regimes, summarized in Table~\ref{tab:overview}.

\begin{table}[ht]
\centering
\caption{Partition of heights $h=\log_2 c$ in the proof of Theorem~\ref{thm:main}.}
\label{tab:overview}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{23mm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{29mm}@{}}
\toprule
Height range & Exclusion method & Reference\\
\midrule
$h<64$ &
  Radical-ordered enumeration ($R<2^{25.6}$, $c\ge R^2$) checking $7{,}087{,}263{,}402$ pairs and
  $10{,}931{,}066{,}903$ third-term tests (\prg{small26.cpp}); $0$ hits. &
  Section~\ref{sec:small}\\
\addlinespace[3pt]
$64\le h<671$ &
  Six placements at $N\in\{12,30\}$ yielding $258$ base rows and $1{,}118$ nonnegative recipes;
  layered prime-power search with continued-fraction, hyperbolic, and lattice recovery
  (\prg{cert.cpp}, $90$ runs, $170$ ratio sectors); $0$ unresolved. &
  Sections~\ref{sec:setup}--\ref{sec:tables}, \ref{sec:search}--\ref{sec:results}\\
\addlinespace[3pt]
$h\ge 671$ &
  Four rational required-excess analytic certificates (\prg{terminal671.py}); negative slopes on
  all four ratio intervals and minimum positive margin $0.0006264855$. &
  Section~\ref{sec:tail}\\
\bottomrule
\end{tabularx}
\end{table}

\needspace{5\baselineskip}
\begin{remark}\label{rem:scope}
We record the scope of the computer-assisted proof.
\begin{enumerate}
\item The Python pipeline (\prg{verify.py -{}-tables}) deterministically regenerates all $258$ base
rows, all $1{,}118$ nonnegative combinations, the certified integer tables \prg{level.inc} and
\prg{level-options.inc}, and the analytic tail certificate (\prg{terminal671.py}) in exact rational
and directed-rounding integer arithmetic; no floating-point optimizer is invoked during
verification.
\item The C++ searcher \prg{cert.cpp} (compiled with signed-overflow and undefined-behavior
traps) executes the $90$ runs on $[64,671)$, while \prg{small26.cpp} executes the $h<64$
enumeration. Dedicated regression suites (\prg{audit.py}, \prg{cross2.py}, \prg{consistency.py},
\prg{filtertest.cpp}, \prg{areatest.cpp}, \prg{logtest.cpp}, \prg{residualtest.cpp},
\prg{recovery.py}, and \prg{test\_coverage.py}) independently verify the table conventions,
filters, recovery routines, directed logarithms, signed price adjustments, and coverage ledger.
\item The cited theorems of \cite{H,J1,J2}, the new local lemmas of
Sections~\ref{sec:setup}--\ref{sec:tables}, and the completeness of the search reduction in
Sections~\ref{sec:small}--\ref{sec:search} are proved analytically in the text. No part of the
argument has been formalized in a proof assistant.
\item This work proves $c<R^{5/2}$ and does not establish $c<R^2$ or $c\ll_\varepsilon R^{1+\varepsilon}$.
\end{enumerate}
\end{remark}

\section{Spectral setup, six placements, and heights}\label{sec:setup}

We work with cyclic degrees $N\in\{12,30\}$. Put
\[
 \zeta=e^{2\pi i/N},\qquad F=\Q(\zeta+\zeta^{-1}),\qquad
 J_N=\{1\le j<N/2:\gcd(j,N)=1\},\qquad g=|J_N|.
\]
Thus $J_{12}=\{1,5\}$ ($g=2$) and $J_{30}=\{1,7,11,13\}$ ($g=4$). For $j\in J_N$ define
\[
 Q_j=\begin{pmatrix}1&\zeta^j\\1&\zeta^{-j}\end{pmatrix},\qquad
 L_j(z)=(z,1)Q_j.
\]
As in \cite[\S1.1]{J2}, since $N/2$ has at least two distinct prime factors ($6$ or $15$),
$\det Q_j$ is a unit and $F(\zeta)/F$ is unramified at all finite places. At every archimedean
embedding $\iota:E\hookrightarrow\C$ of a finite Galois extension $E/\Q$ containing $\zeta$ and all
points in the argument, we use the determinant-one metric
\[
 \|x\|_\iota=|\det(\iota Q_1)|^{1/2}\bigl\|x(\iota Q_1)^{-1}\bigr\|_2,
\]
whose determinant factor has mean logarithm zero. At positive-weight places the target flag is
$[L_1(\omega)]$ with $\omega^N=1$; every such line is fixed by complex conjugation, hence defined
over $F$, and has height $\frac12\log 2$.

We integrate each embedding's order profile $n_j(z)$ against $\dm=\dd z/z^2$, clearing the
coefficient-field average denominator $g$ so that all quantities remain unnormalized. For embedding
index $j\in J_N$ and auxiliary index $i\ge 0$, the test row is
\[
 P_{j,i}^{\mathrm{row}}=\bigl(U^j P_{j,i}(U^N),\,P^*_{j,i}(U^N)\bigr)Q_j,\qquad
 P^*_{j,i}(T)=T^i P_{j,i}(1/T).
\]
In the notation of \cite{H}, at an automorphism $g_0\in\Gal(E/\Q)$ extending the real embedding
$\sigma_j$ ($\zeta\mapsto\zeta^j$) we take the pulled-back line $g_0^{-1}[P_{j,i}^{\mathrm{row}}]$,
so the evaluated line depends only on $j$ and the trailing matrix pulls back to $Q_1$ or $Q_1$ with
exchanged rows. Because complex conjugation fixes $F$, the order itself serves as its own envelope.

The main band at embedding $j$ is $I_{j,0}=[j,N-j)$. Only on $I_{1,0}$ do we raise the order from
$1$ to $2$ and $3$, symmetrically about $N/2$ with half-widths $w>v>0$. The auxiliary bands are
$I_{j,i}=[Ni+j+t_1 i,\,N(i+1)-j-t_2 i)$ of order $1$ (omitting empty intervals), with cut
parameters $(w,v,L_j,t_1,t_2)$ specified in \prg{angles.py}, \prg{angle12.py}, \prg{short.py}, and
\prg{more12.py} ($10$ parameter sets at $N=30$ and $33$ parameter sets at $N=12$). Put
\[
 d=\sum_{j,i}(i+j/N)\int_{I_{j,i}}n_j\dm,\qquad
 \mu_0=\sum_{j,i}\int_{I_{j,i}}n_j(z)\min(z/N,2i+1-z/N)\dm-\frac{g\log 2}{N}.
\]
Thus $\mu_0$ is the loss-free incremental gain per unit of measured depth, net of the flag height.
In all certified tables $d$ is rounded upward and $\mu_0$ downward. Below, $T$ and $V$ denote the
$\mu$-measures of the subsets of $I_{1,0}$ where the order is exactly $2$ and $3$, respectively.

\subsection{The working inequality from the spectral comparison}
Let $n_v=[E_v:\Q_p]/[E:\Q]$, normalize the valuation at $v\mid p$ by $v(p)=1$, and express weights
$w_v$ in units of $\log p$. Let $V_v$ be the sum of local pivots over $F$, $C_v$ the unordered
scalar contact sum of \cite{H}, $D_v$ the sum over embeddings of the local different valuation
times the integral of $n_j^2$, and $A_\infty=g A_{*,\mathbf a}(\mathbf a)/(2[E:\Q])$. Multiplying
\cite[Theorem~10.2]{H} by $g$ and applying \cite[Lemma~10.3 and~(10.7)]{H} yields
\begin{equation}\label{eq:working}
 \sum_p\sum_{v\mid p}n_v\log p
 \left(V_v-\frac12 C_v-\frac14 D_v-g w_v\frac{\log 2}{2}\right)
 \ \le\ \sum_{j,i}\gamma_{j,i}\mathcal H_{j,i}+A_\infty,
\end{equation}
where $\gamma_{j,i}=\int_{I_{j,i}}n_j\dm$ and $\mathcal H_{j,i}$ is the average height of the
pulled-back mark over automorphisms above $\sigma_j$. In $V_v$, slots are processed in increasing
frequency order, breaking ties by increasing embedding index $j$ and then increasing layer; the
factor $p^{-s}$ at frequency $z=p^s u_0$ converts the integral over $u_0\in[1,p)$ to the measure
$\dd z/z^2$.

In \cite{H}, local volumes are defined using primitive rows. Replacing a primitive row by an
integral representative with common content $b_v$ increases every layer's pivot by $b_v$ without
altering the kernels, while reducing the finite height contribution by $-b_v\log p$. Moving that
term to the left side of \eqref{eq:working} allows us to evaluate pivots on integral rows with
common content retained (counted once on order-$1$ bands), leaving only archimedean terms and the
extracted homogeneous denominator on the right.

\subsection{Six placements and archimedean heights}
For each parameter set we form six placements: three cyclic placements measuring $a,b,c$
individually and three dihedral placements measuring the pairs $(a,b),(b,c),(a,c)$.

\subsubsection*{Cyclic placements}
Measuring $a,b,c$ corresponds to $U^N=b/c$, $a/c$, and $-a/b$, respectively. At finite places we
use integral rows, switching to reciprocal coordinates when $v(U)<0$. The leading finite-height
term is $dH$. Writing the normalized homogeneous parameters as
$(x,y)=(1-u,1)$, $(u,1)$, and $(-u,1-u)$, each band adds the archimedean contribution
\begin{equation}\label{eq:arch-cyclic}
 \tfrac12\log\Bigl(|x|^{2j/N}P_{j,i}(x,y)^2+y^{2j/N}P^*_{j,i}(x,y)^2\Bigr),
\end{equation}
where $P_{j,i}(x,y)$ and $P^*_{j,i}(x,y)$ are homogenized to degree $i$. For positive parameters
$(1-u,1)$ and $(u,1)$, positivity of the coefficients permits endpoint evaluation. For the
negative parameter $(-u,1-u)$, either polynomial $f(u)=P_{j,i}(-u,1-u)$ or $P^*_{j,i}(-u,1-u)$
satisfies the Jacobi differential equation
\[
 u(1-u)f''+(1+\alpha-2u)f'+i(i+1)f=0,\qquad \alpha=\pm j/N.
\]
For $i>0$, the derivative of the energy $f^2+u(1-u)(f')^2/(i(i+1))$ equals
$(2u-1-2\alpha)(f')^2/(i(i+1))$. Because the linear factor $2u-1-2\alpha$ is strictly increasing in
$u$, it can change sign only from negative to positive, so this energy has no interior strict local
maximum and attains its maximum on every closed subinterval at an endpoint. This differential
identity is verified term by term over $\Q$ for every polynomial in the generator.

\subsubsection*{Dihedral placements}
Measuring $(a,b)$, $(b,c)$, and $(a,c)$ uses
\[
 r^2=-a/b,\quad b/c,\quad a/c,\qquad U^{N/2}=\frac{1+r}{1-r},
\]
respectively, so $U^N-1=4r/(1-r)^2$. Homogenizing with $A^{N/2}=1+r$, $B^{N/2}=1-r$, and $U=A/B$,
removing $(2i+2j/N)\min(0,v_p(r))$ at finite places combines with the archimedean norm to give the
same leading height $dH$. The minimal extra common content is
\[
 (2i+2j/N)\bigl(\min(v_p(1+r),v_p(1-r))-\min(0,v_p(r))\bigr),
\]
which occurs only at $p=2$ when the unmeasured summand is even: its total contribution across all
bands is $d$ when that summand has $2$-adic valuation $k=1$, and $2d$ when $k\ge 2$.

For the two positive ratios ($r^2=b/c,a/c$), put $s=\sqrt{1-u}$ or $\sqrt u$ and $R_\pm=1\pm s$.
The extra archimedean upper bound on band $(j,i)$ is
\[
 \tfrac12\log\Bigl(R_+^{4j/N}P_{j,i}(R_+^2,R_-^2)^2+R_-^{4j/N}P^*_{j,i}(R_+^2,R_-^2)^2\Bigr),
\]
evaluated using upper endpoints for $R_+$ and $R_-$. All fractional powers and roots are enclosed
from above on a $10^{-12}$ grid via integer bisection: the upper endpoint is first doubled until
its integer power exceeds the target, and then both the chosen grid point and its predecessor are
verified by exact integer powering.

For the negative ratio ($r^2=-a/b$), put $Z=1-2u+2\mathrm{i}\sqrt{u(1-u)}$ (where $\mathrm{i}^2=-1$).
Then $U^N=Z^2$ or its conjugate, $|U|=1$ at every infinite place, and the required archimedean bound
is $\frac12\log(2|P_{j,i}(Z^2)|^2)$. Using the Chebyshev recurrence, $|P_{j,i}(Z^2)|^2$ is expanded
as an integer polynomial in $1+\operatorname{Re}(Z^2)=2(1-2u)^2$; every coefficient is checked to
be nonnegative, so the left endpoint of each $u$-subinterval gives a rigorous upper bound. The
reciprocal polynomial has the same modulus on the unit circle, and Lemma~2.1 of \cite{J2} ensures
no common roots so the row never vanishes.

Moreover, this negative-ratio dihedral placement admits a special archimedean saving. Because
$|U|=1$ under every embedding, the two split coordinates are complex conjugates of equal modulus,
making every evaluation line totally real. For any complex conjugation $c_0$, the pulled-back lines
at $g_0$ and $c_0 g_0$ coincide on every band, and the orders match on both sides. By the grouping
criterion of \cite{H}, the reflected archimedean interaction between two intervals carrying the
same mark therefore takes a \emph{negative} sign in this placement (while all other placements
retain the conservative positive sign).

Multiplying each band's archimedean height by its measure $\gamma_{j,i}$ and absorbing the ratio
defect $-\mu_0\log(X/c)$ (for single-term placements measuring $X$) or
$-(\mu_0/2)\log(XY/c^2)$ (for dihedral placements measuring $X,Y$) into the fee produces an
explicit fee upper bound $F(u)$ on each of the $40$ subintervals of the $u$-mesh.

\section{Stability, spectral costs, and rational constants}\label{sec:costs}

\subsection{Stability criterion}
Because $U^N\ne 1$, the main point $[L_1(U)]$ is distinct from every flag $[L_1(\omega)]$. The
wedge-product bound of \cite[Lemma~5.2]{J1} bounds the height of the main point by
$H/N+(1/2+2/N)\log 2$, so any single flag line receives total weight mass at most
$\frac{2}{N}(H/N+(1+2/N)\log 2)$. Each local weight in units of $\log p$ has the form
$2(t-\delta_0)/N$ or $0$ for a fixed nonnegative rational shift $\delta_0$. Put $H_X=\log X$ for a
cyclic placement measuring $X$, and $H_X=(\log X+\log Y)/2$ for a dihedral placement measuring
$X,Y$. Across all bad primes, the combined depth loss and shift loss are at most $2\log N$, giving
total flag mass at least $2(H_X-2\log N)/N$. If the total mark mass satisfies $M<2$, counting the
entire mark mass $M/g$ on a single line still maintains stability whenever
\begin{equation}\label{eq:stab}
 H_X>2\log N+\frac{2H}{N}+2\left(1+\frac{2}{N}\right)\log 2+\frac{NM}{2g}.
\end{equation}
In the intermediate search ($h\ge 64$), any row involving the smallest summand $a$ is used only
when $\log_2 a\ge h/5+25$; for all other rows, $H_X\ge H-\log 2$. Since $1/5>2/N$ for $N\in\{12,30\}$
and \prg{consistency.py} verifies a strictly positive margin at $h=64$ across all $43$ parameter
sets (minimum margins $10.173558$ at $N=30$ and $7.796887$ at $N=12$), stability holds everywhere
that a row is invoked.

\subsection{Archimedean and finite spectral costs}
Within each embedding $j\in J_N$, list the bands in increasing order of reciprocal frequency
$I=[a,b]$ with order $k_I$ and mark index $i_I$. Write $f(x)=x\log x$ ($f(0)=0$) and
$\Gamma=\gamma+\log(2\pi)$. For intervals $I=[a,b]$ and $J=[c,d]$ put
\begin{align*}
 D_I&=f(b)-f(a)-f(b-a)-\Gamma(b-a),\\
 M_{IJ}&=f(b+d)-f(b+c)-f(a+d)+f(a+c),\\
 L_{IJ}&=f(d-a)-f(d-b)-f(c-a)+f(c-b)\qquad(b\le c).
\end{align*}
Set $\epsilon_{IJ}=-1$ if $i_I=i_J$ and $+1$ otherwise; set $\rho_{IJ}=\epsilon_{IJ}$ in the
totally real negative-ratio dihedral placement of Section~\ref{sec:setup}, and $\rho_{IJ}=1$ in the
other five placements. Integrating $f''(x)=1/x$ over each rectangle gives the direct and reflected
archimedean cost on embedding $j$:
\begin{equation}\label{eq:archsum}
 \sum_I\frac{k_I^2}{4}\left(D_I+\frac12\rho_{II}M_{II}\right)
 +\sum_{I<J}\frac{k_I k_J}{4}\bigl(\epsilon_{IJ}L_{IJ}+\rho_{IJ}M_{IJ}\bigr),
\end{equation}
rounded outward term by term.

At finite places, two frequencies $z$ and $z/q$ ($q=p^s$) share a component over $p$ precisely when
$j\equiv \pm qy\pmod{N/p^{v_p(N)}}$, where $y$ is the lower embedding index. For a high interval
$[l,h)$ and a low interval $[x,y)$, the high-frequency overlap measure is $1/r-1/s$ when
$r=\max(l,qx)<s=\min(h,qy)$, and $0$ otherwise. Every aligned pair contributes
$\frac12(1/e)k_{\mathrm{high}}k_{\mathrm{low}}\log p$ times the overlap measure to the scalar
contact cost, where $e$ is the ramification index of $F$ at $p$ (no small-prime contact is omitted).

For $N=30$, the ramification index at $p\in\{2,3,5\}$ is $e=p-1$, distinct inertial conjugates at
the same shift have contact $1/e$, and the normalized different valuation is $(e-1)/e$ (obtained by
restricting inertia to $p$th roots of unity, since the remaining conductor exceeds $2$). For $N=12$,
both $p=2$ and $p=3$ have $e=2$, with equal-shift contacts $1$ at $p=2$ and $1/2$ at $p=3$
(verified directly from the uniformizers $1+\sqrt3$ and $\sqrt3$). The different term enters
\eqref{eq:working} with the factor $1/4$ of \cite[(10.7)]{H}.

\subsection{Rational enclosures for \texorpdfstring{$\log$, $\gamma$, and $\pi$}{log, gamma, and pi}}
In the table generators, natural logarithms are reduced by powers of $2$ to $[1,2]$ and evaluated
via the first $20$ odd powers of $v=(x-1)/(x+1)\in[0,1/3]$. On a $10^{16}$ integer grid, the tail
$2v^{41}/(41(1-v^2))$ is less than $1$ unit, and multiplying by exact $v^2$ with flooring loses
less than $9/8$ units per step, so $100$ units rigorously enclose the reduced logarithm (as in
\cite[\S6]{J2}). By convexity of $1/x$ with $n=256$,
\[
 \gamma>\sum_{k=1}^{256}\frac1k-\log 256-\frac{1}{512}.
\]
From Machin's identity $(5+\mathrm{i})^4/(239+\mathrm{i})=2+2\mathrm{i}$, truncating the alternating
series for $16\arctan(1/5)-4\arctan(1/239)$ at $10$ and $7$ terms respectively yields a rational
lower bound on $\pi$. Combining these in \prg{consistency.py} certifies
$\Gamma=\gamma+\log(2\pi)>2.4150914597>2.41508$.

\section{Pad\'e marks, bad-prime content, and ordinary-prime bonuses}\label{sec:pade}

For $j\in J_N$ and $i\ge 0$, the primitive Pad\'e coefficients are
\[
 A_k=\frac{1}{D_0}\binom{i}{k}\prod_{r=i-k+1}^i(Nr-j)\prod_{r=k+1}^i(Nr+j)
 \qquad (0\le k\le i),
\]
where $D_0$ is the greatest common divisor of the unreduced coefficients (clearly $\gcd(D_0,N)=1$
from the endpoint coefficients $k=0,i$). Set $e_i=2i+1$ and
$F_i(Z)=Z^j P_{j,i}(Z^N)-P^*_{j,i}(Z^N)$. By \cite[Lemma~2.1]{J2}, the signed coefficients are a
constant multiple of the barycentric interpolation weights on the $2i+2$ nodes
$\{Nk,Nk+j:0\le k\le i\}$, so $F_i(Z)$ vanishes to order exactly $e_i$ at $Z=1$ and $P_{j,i},P^*_{j,i}$
are coprime. (\prg{audit.py} independently checks primitivity, barycentric constants, and endpoint
expansions for all $162$ marks at $N=30$ and $28$ marks at $N=12$.)

\subsection{Bad-prime common content and transverse depth}
Let $p\mid N$ with $\ell=v_p(N)$. By binomial convolution,
\[
 [X^k]P_{j,i}(1+X)=\frac{N^{i-k}(2i-k)!}{k!(i-k)!\,D_0}\prod_{r=i-k+1}^i(Nr-j),
\]
and the same formula with $-j$ replaced by $+j$ gives $[X^k]P^*_{j,i}(1+X)$. Consequently, whenever
$v(U^N-1)=s$, both split coordinates of the integral row have valuation at least
\begin{equation}\label{eq:Ai}
 A_i(s)=\min_{0\le k\le i}\left((i-k)\ell+ks+v_p((2i-k)!)-v_p(i!)+v_p\!\binom{i}{k}\right)
 \ \ge\ i\min(s,\ell).
\end{equation}
The common barycentric multiplier has $p$-adic valuation $i\ell+v_p(i!)$. Since the highest-order
divided difference of any integer polynomial on integer nodes is an integer (as seen by dividing by
the monic node polynomial), applying this to the falling factorials $\binom{x}{k}$ and dividing by
$k!$ gives
\[
 v_p\bigl([X^k]F_i(1+X)\bigr)\ \ge\ \max\bigl(0,\,i\ell+v_p(i!)-v_p(k!)\bigr)\qquad(k\ge e_i).
\]
Hence, when $v(U-\omega)=t>0$, the transverse flag coordinate has valuation at least
\begin{equation}\label{eq:Bi}
 B_i(t)=e_i t+\min_{e_i\le k\le Ni+j}
 \Bigl(\max\bigl(0,\,i\ell+v_p(i!)-v_p(k!)\bigr)+(k-e_i)t\Bigr).
\end{equation}
Both $A_i(s)$ and $B_i(t)-e_i t$ may be frozen at smaller values of $s,t$ for anchor propagation.
On an order-$1$ auxiliary band, the common content transfers directly to the integral pivot, giving
the positive-weight base lower bound $\min(A_i+x/2,\,B_i-x/2)$ where $x=z w_p$ (with $A_i=0$ and
$B_i=e_i t$ at ordinary primes $p\nmid N$).

\subsection{Ordinary-prime Frobenius bonuses}
For $p\nmid N$, an order-$1$ high slot $(j,i)$ at frequency $z$ can obtain a bonus of $1$ from an
aligned lower slot $(y,r)$ at frequency $z/q$ ($q=p^s>1$) whenever $q e_r>e_i$. The script checks
directly in $\F_p[Z]$ that the cross-product of the high split row with the coordinatewise $q$th
power of the low split row vanishes modulo $p$ (exchanging the two coordinates when
$qy\equiv -j\pmod N$) and that $P_{y,r}(1)$ is a $p$-adic unit. At most one lower shift is used per
high subinterval and per prime.

To guarantee primitivity of the low row at every point of $\mathbb P^1(\overline{\F}_p)$ (including
$\infty$) before dividing out the cross-product relation at zero weight, \prg{cross2.py} restricts
to shifts for which both endpoint coefficients of $P_{y,r}$ are $p$-adic units and $P_{y,r},P^*_{y,r}$
are coprime modulo $p$, verifying that every tabulated maximum bonus measure is achieved within
this subset. At zero weight, the vanishing low reading therefore lifts the high integral pivot by
at least $1$. At positive weight $t=m\ge 1/2$, the low longitudinal coordinate is a unit, while
the $q$th power of the low transverse coordinate starts at order $q e_r\ge e_i+2$ (since $p$ is
odd and $q e_r>e_i$ have the same parity). Hence both the $e_i$th and $(e_i+1)$th Taylor
coefficients of $F_i(1+X)$ vanish modulo $p$, raising the transverse valuation by at least $1$ even
when $t=1/2$. Meanwhile the low kernel improves the first input column by at least
$\min(1,(q e_r t-x)_+)$; since $(q e_r-e_i)t\ge 1$, the minimum of the two coordinates increases by
at least $1$ overall, as in \cite[Lemma~5.3]{J1}.

\section{Isolated multi-layer local bounds}\label{sec:isolated}

Let $\eta$ generate the evaluation kernel in the local component $\SR$ at a slot, and let $T_s$
denote a multiplicative bracket of valuation $s$. For a coordinate $y$ of depth $t$ at the flag
whose linear and quadratic jet coefficients lie in $T_{t-\tau_1}\SR$ and $T_{t-\tau_2}\SR$ with
$\tau_2\ge 2\tau_1$, put $b_*=\min(x/2,\,t-x/2)$. By \cite[Lemma~4.1 and Proposition~4.2]{J1}
(swapping columns to the reciprocal coordinate when $x>t$), the isolated pivot totals satisfy
\begin{equation}\label{eq:I123}
 I_1=b_*,\qquad I_2\ge\min(2b_*,\,t-\tau_1),\qquad I_3\ge b_*+\min(2b_*,\,t-\tau_2).
\end{equation}
For unramified integral coordinates with $(\tau_1,\tau_2)=(1,2)$, \cite[Proposition~4.2]{J1} also
gives the clipped bound for $k\in\{1,2,3\}$:
\[
 I_k\ \ge\ \min_{0\le l\le k}\Bigl(\bigl(\tfrac{k}{2}-l\bigr)x+l\max\bigl(0,\,t-(k-l)\bigr)\Bigr).
\]
At zero weight with linear and quadratic bounds $(d_1,d_2)$, the main-band total is at least
$Z(d_1,d_2)=T\min(0,d_1)+V\min(0,2d_1,d_2)$. For a root $V_0^n=p^k b$ with $b$ an unramified unit,
$s=k/n$, $\ell=v_p(n)$, and local different valuation $\delta$, the wild-ramification expansion of
\cite[Lemma~4.5]{J1} yields
\begin{equation}\label{eq:wild}
 (a_1,a_2)=\begin{cases}(\delta-1,\,\min(-1,2\delta-2))&k>0,\\ (\delta,\,0)&k=0,\end{cases}
 \qquad d_1=s+a_1-\ell,
\end{equation}
\[
 d_2=s+\min(a_2-\ell,\,a_1-\ell-1+\delta,\,2a_1-2\ell-v_p(2)).
\]
When $p$ is tamely ramified and the main coordinate lies in an unramified extension of the local
base field, expanding in powers of a local uniformizer gives $d_i\ge t-i/e$ for an element of
depth $t$.

\subsection{Cyclic placements}
At a measured prime $p$ with $m=v_p(X)$ and $\ell=v_p(N)$, take $t=m-\ell$ whenever $m>\ell$. The
$p$-adic logarithm and exponential place $U/\omega$ in an unramified extension (at the boundary
$p=2,m=\ell+1$, the final square root reduces to an unramified quadratic equation with unit
derivative, as in \cite[\S6.1]{J2}). Ordinary primes use the unramified bound above. For
$(N,p)\in\{(12,2),(12,3),(30,3),(30,5)\}$ we have $\delta\ge 1/2$, so expanding $p^t$ gives
$(\tau_1,\tau_2)=(1/2,1)$; for $(N,p)=(30,2)$ we use $(1,2)$. When $m\le\ell$, the main mark uses
zero weight and auxiliary marks retain their common content. For $N=12,p=2,m=2$, taking a square
root in an unramified extension before extracting the sixth root yields $(d_1,d_2)=(0,-1)$.

At an unmeasured prime with integral chart $U$ or $1/U$ and $s=m/N$, ordinary primes give
$(s-1,s-2)$, while bad primes use \eqref{eq:wild} with $\ell=v_p(N)$. At $N=12,p=2,m=2$, we have
$V_0^6=2\sqrt b$ where the odd unit $b$ has its square root in an unramified extension of
$\Q_2(\sqrt3)$ (since $b$ or $b/3$ is $\equiv 1\pmod 4$), yielding $(s-1,s-3)$ after the sixth root.

\subsection{Dihedral placements}
If $p$ divides one of the two measured summands with valuation $m$, let $r_0\in\{r,1/r\}$ have
valuation $m/2$. Up to sign,
\[
 \pm U^{N/2}=\frac{1+r_0}{1-r_0},\qquad v(U^N-1)=\frac{m}{2}+2\,\one_{p=2}.
\]
At ordinary primes, $t=m/2$ with the tame bound (and the unramified bound when $m$ is even), while
unmeasured ordinary primes use the zero-weight bound with $s=2m/N$.

For odd bad primes $p\in\{3,5\}$ dividing $N$, the even ramification index $e$ places $r_0$ in an
unramified extension of the local base field. When $m\ge 3$, we take $t=m/2-1$ with losses
$(\tau_1,\tau_2)=(1/2,1)$ (at the critical case $p=3,m=3$, writing the cube root as $1+\pi Y$ with
$\pi=\zeta_3-1$ and dividing by $\pi^3$ gives a unit derivative modulo the maximal ideal, so the
root remains unramified; all larger $m$ follow from $p$-adic logarithms). For $m\in\{1,2\}$ we use
zero weight with $(d_1,d_2)=(-1,-2)$. Unmeasured odd bad primes have $U^{\pm N/2}=p^m$ times an
unramified unit and follow the cyclic formulas.

For measured $p=2$: at $N=30$, take $t=m/2+1$; extracting the square root for $r_0$ loses at most
$(2,5)$, which is preserved by expanding $1+2r_0/(1-r_0)$ and taking the odd $15$th root. At
$N=12$ and $m\ge 2$, take $t=m/2$; setting $Y=(U/\omega-1)/2$ gives
\[
 \frac{(1+2Y)^6-1}{4}=\frac{r_0}{2(1-r_0)},
\]
whose left side is an integral polynomial with zero constant term and unit derivative, while the
right side has depth $t-1$ and losses at most $(1,3)$. Solving order by order with a $T_{t-1}$
constant lift yields quadratic cross-terms of depth at least $2(t-2)\ge t-4$; multiplying back by
$2$ preserves the losses $(1,3)$. At $N=12,p=2,m=1$, we have $v(U^6\mp 1)=3/2$ with linear and
quadratic bounds $(1/2,-3/2)$; absorbing the constant lift into the bracket retains $(0,-3/2)$, and
extracting the sixth root yields $(-1,-3)$.

Finally, for an unmeasured even summand of $2$-adic valuation $k$: at $k=1$, $v(1\pm r)=1/2$ and
both $N=30$ and $N=12$ (where $r$ lies in an unramified extension of $\Q_2(\sqrt3)$) admit
$(d_1,d_2)=(-1,-3)$; at $k=2$, $r$ lies in an unramified extension of $\Q_2$, giving $(0,0)$ at
$N=30$ and $(-1,-3)$ at $N=12$; at $k\ge 3$, $r\in\Q_2$ gives depth $s=2(k-2)/N$ with $(s-1,s-3)$ at
$N=12$ and $(s-1,s-2)$ at $N=30$. All unmeasured even cases additionally receive the common content
of Section~\ref{sec:setup} (plus an extra $i$ per auxiliary band when $k=1$, since $v(U^N-1)=1$).

\section{Shared-column constraints and higher-layer propagation}\label{sec:shared}

In this section we establish the local bad-prime ($p\mid N$) improvements obtained by exploiting
earlier lower-frequency slots on the same component. Because Section~\ref{sec:pade} applied only to
$p\nmid N$, there is no overlap. Slots are processed in increasing frequency order, breaking ties
by increasing embedding index $j$ (so at $q=1$ only $y<j$ is available).

\subsection{Multi-kernel simultaneous elimination at \texorpdfstring{$p\mid N$}{p | N}}
Fix a high slot at $(j,z)$ with $x=z w_p$, and consider earlier main-band slots $(y,z/q)$
($z/q\in[y,N-y)$) aligned with $(j,z)$ via $j\equiv \pm qy\pmod{N/p^\ell}$ (in the unmeasured polar
case we require the plus sign so that $\zeta$ extends consistently on the same unramified component
of $F(\zeta)/F$; reciprocal charts swap both coordinates simultaneously). Let $\eta_i$ be the
parameter of the $i$th selected low slot (ratio $q_i$), with contact at least $d_0=1/e$ at the high
slot and at most $d_1=\max(1/e,\delta)$ at every other low slot in that slot's normalization (thus
$d_1=1/e$ for $N=30$, and $d_1=1$ at $N=12,p=2$).

Let $X,Y$ be the shift-normalized column inputs at the high slot. Vanishing of the first layer at
low slot $i$ gives, at a measured prime of depth $t$,
\begin{equation}\label{eq:lowcond}
 X\in\eta_i\SR+T_{q_i t-x}\SR,\qquad Y\in\eta_i\SR+T_{x-q_i t}\SR,
\end{equation}
whenever the respective bracket exponent is nonnegative (using only the first when only a lower
bound on $t$ is known). In the unmeasured polar case the exponent in the first relation is replaced
by $q_i y t$ with $t=v(U_0)$; in zero-weight near-flag cases we use the first relation with the
corresponding flag depth.

\begin{lemma}[Simultaneous elimination across $k$ low slots]\label{lem:multikernel}
Suppose $k$ earlier slots yield conditions of the form \eqref{eq:lowcond} on the same column
(say $X$) with bracket exponents at least $L+q_i(k-1)d_1$, where $0\le L\le k d_0$. Then
$v(\theta X)\ge L$ at the high slot.
\end{lemma}

\begin{proof}
For each $i\in\{1,\dots,k\}$, divide the evaluation of $X$ at low slot $i$ by the product of the
evaluations of the other $k-1$ parameters $\prod_{r\ne i}\eta_r$ at slot $i$. Each factor has
contact at most $d_1$ in slot $i$'s units, so the quotient has valuation at least $L/q_i$ at slot
$i$; lifting it integrally gives a correction in $T_L\SR\cdot\prod_{r\ne i}\eta_r$ (since $T_L$ has
valuation $L/q_i$ at slot $i$). Subtracting the sum of these $k$ corrections from $X$ leaves a
remainder vanishing at all $k$ low slots, hence divisible by $\prod_{i=1}^k\eta_i$ (as distinct
parameters do not vanish at each other's slots). At the high slot each correction lies in $T_L\SR$,
and the product $\prod_{i=1}^k\eta_i$ has valuation at least $k d_0\ge L$.
\end{proof}

If the high row has longitudinal and transverse bounds $A,B$ with $D=B-A$, then an extra lower
bound $L$ on $X$ with $x\le D-L$ increases the first pivot by at least $L$, and symmetrically on
$Y$ for $x\ge D+L$ (on multi-layer main bands, restricting the input space preserves all subsequent
isolated layer bounds). Sorting the available ratios $q_i$ on a fixed overlap subinterval and
letting $q_+$ be the $k$th largest and $q_-$ the $k$th smallest, put
\[
 D_+=\min\bigl(D,\,q_+(t-(k-1)d_1)\bigr),\qquad
 D_-=\max\bigl(D,\,q_-(t+(k-1)d_1)\bigr).
\]
Then the $k$th sublayer contributes
\[
 [D_+-x-(k-1)d_0]_0^{d_0}+[x-D_--(k-1)d_0]_0^{d_0},\qquad
 [v]_0^b=\min\bigl(b,\max(0,v)\bigr),
\]
because positivity of the $k$th term implies $t-(k-1)d_1>0$ and saturation of the preceding $k-1$
sublayers in that direction. At zero weight, we sort $q_i(t-(k-1)d_1)$ (or $q_i(yt-(k-1)d_1)$) and
take the largest threshold met by $k$ slots, capped by $k d_0$ and $D$. For $m\le 10$ this layered
formula is evaluated directly; for anchor propagation at higher $m$, a coarser version counts full
$d_0$-steps on the same side of the high and low tent centers with $w_p=2t/N$: freezing $A$ and
$B-e_i t$, the admissible intervals $z\le(N/2)(q_i-(kd_0+q_i(k-1)d_1)/t)$ and
$z\le(N/2)(e_i+\min(0,B-e_i t-A-kd_0)/t)$ only expand as $t$ grows.

\subsection{Persistence through higher layers (first embedding at \texorpdfstring{$N=12$}{N = 12})}
For the first embedding of the $N=12$ construction ($e=2$, $d_0=1/2$), we propagate low-slot kernel
conditions through all $k\in\{1,2,3\}$ layers of the main band.

\begin{lemma}[Persistence through higher layers]\label{lem:persist}
Let $f\in\SR$ satisfy $v(\theta f)=d_0\ge 0$. Suppose that after multiplying the high row by
$T_{-q}$, the high reading of every column satisfying earlier low-slot conditions belongs modulo
$\eta^k$ to $T_q(f\SR+T_\rho\SR)$ with $\rho\ge k d_0$. Then each of the first $k$ pivots at the
high slot is at least $q+d_0$.
\end{lemma}

\begin{proof}
After removing $T_q$, write the reading modulo $\eta^k$ as $fA+T_\rho B$, whose evaluation has
valuation at least $d_0$. If the reading vanishes at the current layer, then
$v(\theta A)\ge \rho-d_0$, so $A=\eta A_1+T_{\rho-d_0}A_2$ for $A_1,A_2\in\SR$. Since
$fT_{\rho-d_0}A_2+T_\rho B$ vanishes on evaluation and lies in $T_\rho\SR$, dividing by $\eta$
keeps the reading in $f\SR+T_{\rho-d_0}\SR$ to order one less. Iterating $k$ times yields the
claim.
\end{proof}

Applying \eqref{eq:lowcond} at $z/p^j$ gives $X\in\eta_j\SR+T_{p^j t-x}\SR$ for $t\ge x/p^j$; if
both $z/p^j$ and $z/p^{2j}$ are available, evaluating $X=\eta_{2j}A+T_{p^{2j}t-x}B$ at $z/p^j$
gives $v(\theta_j A)\ge t-x/p^j-1/e$, hence
\begin{equation}\label{eq:doublecol}
 X\in\eta_{2j}\eta_j\SR+T_{p^j t-x-p^j/e}\SR
\end{equation}
whenever the last exponent is nonnegative. On the main band of the first embedding at $N=12$
($p\in\{2,3\}$):
\begin{itemize}
\item At positive weight, on $z\ge p^{s_0}$ with $t-x\ge(k-1)/2+ks_0/2$ ($s_0=1$, or $s_0=2$ at
$p=2$), Lemma~\ref{lem:persist} with $f=\eta_1$ or $\eta_2\eta_1$ preserves a total gain of
$k s_0/2$ over the isolated bound $kx/2$; on the layer-$1$ transition region we integrate
$\min(1/2,(t-x)_+)$.
\item At zero weight (unmeasured prime with $t=m/12$), using even shifts $z/p^2$ and $z/p^4$ keeps
the unramified quadratic basis invariant: on the main band ($k\ge 2$) when $t\ge d_{p,k}+k/2$
(where $d_{2,2}=d_{3,2}=2$, $d_{2,3}=5$, $d_{3,3}=3$), Lemma~\ref{lem:persist} yields $k/2$ in
total; on auxiliary bands with $t\ge 1$ and $p^4\le z<11p^2$, \eqref{eq:doublecol} yields a total
first-layer gain of $1$.
\end{itemize}
Slots already using these increments are excluded from the additional bounds below, and we always
maximize over a single consistent weight choice.

\subsection{Unit-case gains, low-multiplicity refinements, and second-coordinate bounds}

\subsubsection*{Unit-case first layer ($p\in\{3,5\}$, $p\nmid abc$)}
Here $p\parallel N$; set $M_p=N/p$. In both cyclic and dihedral placements $U^N$ is an unramified
unit. Let $\Omega$ be the root of unity with the same residue as $U$ such that $\Omega^N$ is the
Teichm\"uller lift of the residue of $U^N$; then $v(U-\Omega)\ge 1/p$. At $p=3$ the residue of
$U^N$ is $-1$; at $p=5$, its residue order is $2$ or $4$ in cyclic placements, and in dihedral
placements $((1+r)/(1-r))^2$ equals $-1$ if $r\in\F_5$ (since $r^2=4$) or has order $3$ if
$r\notin\F_5$ (since $r^5=-r$). For each admissible order of $\Omega^{M_p}$, we sum all gains and
then take the minimum over admissible orders.

Since $P_{j,i}(T)\equiv u_0(T-1)^i\pmod p$ for a unit $u_0$, the high integral row is primitive
with split-coordinate ratio $(-1)^i\Omega^j$ to precision $1/p$. A lower main slot $y$ ($y<j$ when
$q=1$) aligns whenever
\[
 j\equiv\epsilon qy\pmod{M_p},\qquad (\Omega^{M_p})^{(j-\epsilon qy)/M_p}=(-1)^i.
\]
Evaluations on the same component agree modulo precision $1/e\ge 1/p$ via the $q$th Frobenius power
(swapping rows when $\epsilon=-1$), so the vanished low reading lifts the high first pivot by at
least $1/p$ (counted once per high frequency via the union of intervals). Additionally, for
$N=30,p=5$ in the unit case, choosing a uniformizer $\pi$ with $\pi^4=5$ in an unramified extension
places the linear and quadratic coefficients of $5-\langle 5\rangle$ in $\eta=\pi-\langle\pi\rangle$
at valuations at least $3/4$ and $1/2$, improving $d_2$ in \eqref{eq:wild} from $-1$ to $-1/2$.

\subsubsection*{Low-multiplicity dihedral refinements}
At an odd bad prime $p\mid N$ with $m\in\{1,2\}$, put $s=m/2\le 1$ and $\xi=U/\omega-1$, so
$(1+\xi)^{N/2}-1=R:=2r_0/(1-r_0)$ and $v(\xi)=s/p$. Here $R$ lies in an unramified extension of the
local base field with jet bounds $(s-1/e,s-2/e)$. Lifting the constant term in $T_{s/p}$, the first
derivative has valuation $1$ and the second divided derivative has valuation at least $1$, giving
$d_1=s-1/e-1$ and $d_2=\min(d_1-1/e,2d_1)$. This adds $T/2+V$ at $p=3,m=2$, and $T/4+V/2$ (resp.\
$3T/4+3V/2$) at $p=5,m=1$ (resp.\ $m=2$).

Similarly, at $N=12,p=2,m=1$ (measured dihedral), setting $V_0=U/\omega-1$ gives
$V_0^2+2V_0$ of depth $3/2$ with jet bounds $(1/2,-3/2)$ and $v(V_0)=3/4$, solving to
$(d_1,d_2)=(-1/2,-5/2)$ and adding $(T+V)/2$ over Section~\ref{sec:isolated}. For unmeasured
$k=1$ at $N=12,p=2$, the main row has flag depth $1/4$, yielding an extra $1/4$ on layer~$1$ over
$[2,11)$ (accounted separately from auxiliary common content).

\subsubsection*{Second-coordinate restriction on layers 2 and 3}

\begin{lemma}\label{lem:secondcoord}
At a zero-weight main slot with integral row $(1,b_0+\eta b_1+\eta^2 b_2)$ ($b_i\in T_{d_i}\SR$),
suppose that after layer~$1$ vanishes, the second input $Y$ has $v(\theta Y)\ge\alpha\ge 0$. Then
layer~$2$ is at least $\min(0,d_1+\alpha)$ and the sum of layers~$2$ and~$3$ is at least
\[
 \min(0,\,d_1,\,2d_1+\alpha,\,d_2+\alpha),
\]
in addition to any first-layer gain already obtained.
\end{lemma}

\begin{proof}
After layer~$1$ vanishes, write $X=\eta X_1-b_0 Y$ and $Y=T_\alpha Y_1+\eta Y_2$, relaxing to three
arbitrary integral inputs. Dividing by $\eta$ gives, up to order $2$,
\[
 (1,\,C+\eta D,\,\eta b_1),\qquad C=T_\alpha b_1,\quad D=T_\alpha b_2.
\]
The second pivot is $s=\min(0,v(\theta C))\ge\min(0,d_1+\alpha)$. If $s=0$, eliminating the first
column gives third pivot at least $\min(0,d_1+\alpha,d_2+\alpha,d_1)$. If $s<0$, lifting
$(\theta C)^{-1}$ to $\beta\in T_{-s}\SR$ yields the third-layer entries
$(1-\beta C)/\eta-\beta D$, $C$, and $b_1$, whose minimum valuation is at least
$\min(0,d_1+\alpha-s,d_2+\alpha-s,s,d_1)$; adding back $s\ge d_1+\alpha$ gives the claim.
\end{proof}

The low-multiplicity tables use the five low main slots $(N,p,q,y)$ of Table~\ref{tab:lowslots},
each satisfying $qy\equiv -1\pmod{N/p^\ell}$, whenever $z/q\in[y,N-y)$. In unmeasured polar cases
the two residual limits are opposite coordinate axes, and in odd bad-prime unit cases $U^{N/p}$ has
residue $\ne 1$; hence the determinant of the two rows is a unit, giving $\alpha=1/e$. In
zero-weight near-flag cases where the exact depth satisfies $t<1/e$, the low transverse coordinate
has depth at least $\min(qt,1/e)>t$ while the determinant has exact depth $t$, yielding
$\alpha=1/e-t$ (used for cyclic $t=m/p^\ell$, odd-prime dihedral $t=m/(2p)$, and unmeasured
$N=12,p=2,k=1$ with $t=1/4$). Whenever this bound exceeds the isolated later-layer bound of
Section~\ref{sec:isolated}, it replaces it.

\begin{table}[ht]
\centering
\caption{Low main slots $(N,p,q,y)$ satisfying $qy\equiv -1\pmod{N/p^\ell}$ used for Lemma~\ref{lem:secondcoord} and Section~\ref{sec:twocol}.}
\label{tab:lowslots}
\begin{tabular}{@{}rrrr@{}}
\toprule
$N$ & $p$ & $q$ & $y$\\
\midrule
12 & 2 & 2 & 1\\
12 & 3 & 3 & 1\\
30 & 2 & 2 & 7\\
30 & 3 & 9 & 1\\
30 & 5 & 5 & 1\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Two-column constraints, central positive-weight gains, and successive low shifts}\label{sec:twocol}

\subsubsection*{Sequential independent pairs at zero weight}
At a zero-weight high slot $(j,z)$, transport the residual direction of each earlier primitive
aligned slot $(y,z/q)$ ($q=p^s$) to $(j,z)$ by $q$th Frobenius. Primitivity holds automatically in
both polar cases (unit endpoint coefficients, giving one of the two coordinate axes according to
the sign of $qy\equiv\pm j\pmod{N/p^\ell}$) and odd bad-prime unit cases (where auxiliary mark $l$
transports the split ratio $(-1)^{ql}\Omega^{\epsilon qy}$, tracked modulo $2o$ by
$2(\epsilon qy-j)/(N/p)+oql$ where $o$ is the order of $\Omega^{N/p}$). Two distinct residual
directions force both high input columns to have evaluation at least $d=1/e$, raising layer~$1$ by
at least $(d-jt)_+$ (polar) or $d-1/p$ (unit).

\begin{proposition}[Sequential independent pairs]\label{prop:pairs}
Order earlier aligned slots by increasing frequency (decreasing $q$) and greedily partition them
into $k$ consecutive blocks, each accumulating complete equal-frequency groups until two distinct
residual directions appear, with $k_0\in\{k-1,k\}$ blocks strictly below frequency $z$. Then both
input columns at $(j,z)$ have valuation at least $kd$. On a multi-layer main band with isolated
zero-weight jet bounds $(d_1,d_2)$, the two- and three-layer totals are at least
$2k_0 d+b_1$ and $3k_0 d+b_2$, where
\[
 b_1=\min(d_1,-d),\qquad b_2=\min(2d_1,d_2,-2d).
\]
\end{proposition}

\begin{proof}
Lifting the two independent readings of the first pair yields a matrix $M$ that is invertible over
the local component at all higher slots, so the input column takes the form
$M^{-1}\diag(\eta_1,\eta_2)c'$. At every strictly higher slot, both $\eta_1$ and $\eta_2$ equal the
same local uniformizer up to higher-order shift brackets (of depth $>1/e$). Factoring out this
uniformizer leaves subsequent residual directions transformed by a single Frobenius-compatible
invertible matrix, allowing the decomposition to iterate across all $k$ pairs (the last pair, if it
uses an equal-frequency slot, only needs parameter valuation $\ge 1/e$). Thus both columns have
valuation at least $kd$. For $k_0$ strictly earlier pairs on a multi-layer band, the product matrix
has constant term in $T_{k_0 d}$ times an invertible matrix, with linear and quadratic terms of
valuations at least $(k_0-1)d$ and $(k_0-2)d$. Factoring out $T_{k_0 d}$ and transforming to the
unit chart gives new jet bounds at least $b_1$ and $b_2$ (since $d_1-d\ge\min(2d_1,-2d)$), proving
the multi-layer bounds.
\end{proof}

In the tables, layer~$1$ takes total gain $kd$ (replacing any smaller bound from
Sections~\ref{sec:shared}.1--\ref{sec:shared}.3), while multi-layer bands (when $t\le d$ or in the
unit case) take the maximum of adding $(k-1)d$ to the bound of Lemma~\ref{lem:secondcoord} and
substituting Proposition~\ref{prop:pairs}.

\subsubsection*{Central positive-weight gain}
At the low main slots of Table~\ref{tab:lowslots} with positive weight, let $v=|t-x|$. The low
equation bounds $X$ at the high slot by $\min(d,(qt-x)_+)$. Whether $x\le t$ or $x>t$ (reciprocal
chart), after layer~$1$ vanishes the second coordinate has depth at least
$\alpha=(\min(d,(q-1)t,\tau_1)-v)_+$. Since $d\le\tau_1$ and $\tau_2\ge 2\tau_1$, applying
Lemma~\ref{lem:secondcoord} with $d_i$ replaced by $v-\tau_i$ increases both the two- and
three-layer bounds by at least $\alpha$ whenever $\alpha>0$ (disjoint from the large-$v$
propagation region; at $N=30,p=2$ cyclic, $t=1$ is skipped to avoid overlap with unramified
clipping). With unshifted $w_p=2t/N$, $(\tau_i-v)_+-(\min(d,(q-1)t)-v)_+$ is nonincreasing in $t$,
so this improvement propagates from anchors.

\subsubsection*{Two low shifts approaching the same flag}
At a zero-weight low-multiplicity main slot of exact depth $t<d$ whose lower slots approach the
same $F$-flag at depth $t$, a single $p$-shift gives column depths at least $t+\alpha$ and $\alpha$
by Lemma~\ref{lem:secondcoord}, where $\alpha=\min(d-t,(p-1)t)$. Moving up by another $p$-shift, if
$p\alpha\ge d$, Frobenius compatibility modulo precision $d$ forces both columns at the high slot
to have depth at least $d$. This applies at $N=12$ for $p=2$ ($z\ge 4$, embeddings $j=1,5$) and
$p=3$ ($z\ge 9$), and at $N=30$ for $p=3$ ($z\ge 21$, via $z/3$ on $j=7$ and $z/9$ on $j=1$) and
$p=5$ ($z\ge 25$). Since $-d_1\ge d$ and $d_1-d_2\ge d$ in all $11$ tabulated cases (verified by
\prg{consistency.py}), layer~$1$ improves from $t$ to $d$ and the later layers gain an additional
$t$; for unmeasured dihedral $N=12,p=2,k=1$, every auxiliary slot at $z\ge 4$ likewise gains $d$ on
layer~$1$ from $z/2^s,z/2^{s+1}$.

\subsubsection*{Zero-weight double low shift at $N=12,p=2,m=3$}
In the degree-$12$ cyclic placement at measured $p=2,m=3$, we may take $t=1$ at zero weight (jet
bounds $1,0$). For $z\ge 2$, the first low shift gives $X\in\eta_1\SR+T_2\SR$; writing
$X=\eta X_1-b_0 Y$ after layer~$1$ vanishes and evaluating at $z/2$ (where $X$ has depth $\ge 1$,
$b_0$ has depth $1/2$, and $\eta$ has depth $1/4$) gives $X_1$ depth $\ge 1/4$ at $z/2$, hence
$\ge 1/2$ at $z$, adding $1/2$ on layer~$2$ (retaining $\ge 0$ on layer~$3$). For $z\ge 4$, using
both $z/4$ and $z/2$ gives $X$ depth $\ge 2t-1=1$ at $z$, lifting layer~$1$ to $1$. On
order-$2,3$ bands, this standalone zero-weight pass yields total gain $1$ on $[2,4)$ and $3/2$ on
$[4,11)$. For $11\le m\le 24$, we take the larger of the anchor-propagated bound and direct
unshifted integration.

\section{Integer tables and shifted-weight propagation}\label{sec:tables}

For each placement, the loss-free reference contribution of a prime dividing a measured summand to
power $m$ is $\mu_0 m$ (cyclic) or $\mu_0 m/2$ (dihedral), and $0$ if unmeasured. Write
$g_{p,j}(m)$ ($j\in\{a,b,c\}$) for the certified lower bound on the local contribution minus this
reference, and $g_{p,0}(0)$ for the unit allowance at $p\in\{3,5\}$ when $p\nmid abc$ (since
$a+b=c$ and $\gcd(a,b)=1$, $2\mid abc$ always). Ordinary-prime main losses are nonincreasing for
$m\ge 3$ and unmeasured gains are nondecreasing; at bad primes, each frozen choice of linear bounds
grows by at least the reference slope as $t$ and $w_p$ increase together, by superadditivity of
minima.

One boundary case requires explicit checking: on the right half of the $N=12$ cyclic main band at
$p=2$, a weight shift $\le 1$ has $t-x\le 1$, preventing extra order-$2,3$ steps, except at
order~$1$, depth~$1$, shift~$1$, where a double shift can add a step. \prg{audit.py} verifies on
all $33$ degree-$12$ parameter sets that depth~$2$ attains at least the same desloped lower bound
without propagating that step. Beyond $m=120$, every column is extended by its propagated lower
bound at $120$, and replacing each entry for $m\ge 3$ by $\min_{r\ge m}$ enforces monotonicity for
$m\ge 3$ (keeping $m=1,2$ exact). Every row thus yields a necessary inequality
\begin{equation}\label{eq:base-row}
 \sum_{p\mid abc}g_{p,j(p)}(m_p)\log_2 p
 +\sum_{\substack{p\in\{3,5\}\\p\nmid abc}}g_{p,0}(0)\log_2 p
 \ \le\ F(u)+(d-\mu_0)h.
\end{equation}

\subsection{Fixed weight shifts for anchor propagation}
At larger multiplicities we also allow the fixed weight shift $\delta_0=1/(p-1)$ with
$w_p=2(t-\delta_0)/N$ whenever $t>\delta_0$ (for $p\in\{2,3,5\}$ at $N=30$ and $p\in\{2,3\}$ at
$N=12$). At each anchor $m\in\{1,2,3,4,5,6,9,11,14,19,25,36,50,72,100,120\}$, we recompute the
full local gain while clipping the longitudinal and transverse sublayers of Section~\ref{sec:shared}
to $z\le (N/2)\min(e_i,q_+)$ and $z\ge (N/2)\max(e_i,q_-)$, respectively, so that $e_i t-x$ and
$q_+ t-x$ (resp.\ their negatives) are monotone in $t$.

On the main band ($k\in\{2,3\}$) with $s=x-t$ (for $N=30$) or $s=t-x$ (for $N=12$), subtracting
$kt/2$ yields the piecewise-linear profile
\[
 -\frac{k}{2}|s|-(\tau_{k-1}-|s|)_+ +(d_0-|s|)_+
\]
at $N=30$, and
\[
 -\frac{k}{2}|s|-(\tau_{k-1}-|s|)_+ +\one_{z\ge p}\bigl(\min(d_0,s_+)+(d_0-|s|)_+\bigr)
\]
at $N=12$ (since $z<11$, $(p-1)t\ge d_0$, and on $z>6$ we have $s<\delta_0\le 1$, so no extra full
steps occur there). Because $d_0\le\tau_{k-1}$, both functions are continuous with Lipschitz
constant at most $k/2$ (and at most $1/2$ on order-$1$ subintervals). Increasing $t$ by $a>0$
shifts $s$ by $\pm a(2z/N-1)$, so the net gain grows by at least $ka\min(z/N,1-z/N)$---matching the
loss-free reference slope after subtracting the flag charge. For $N=30$, \prg{consistency.py}
further checks all $474$ auxiliary-content pairs ($158$ marks $\times$ $3$ primes) to verify that
full-depth content dominates initial dihedral content, and confirms monotonicity across all $3{,}096$
final measurement columns. Scaling to $10^6$ (rounding left sides down and right sides up),
\prg{levelgen.py} outputs $258$ base rows (\prg{level.inc}) and $1{,}118$ nonnegative rational
recipes (\prg{level-options.inc}).

\section{The small-height enumeration (\texorpdfstring{$h < 64$}{h < 64})}\label{sec:small}

\begin{proposition}\label{prop:small}
No coprime positive triple $a+b=c$ with $c<2^{64}$ satisfies $c\ge \rad(abc)^{5/2}$.
\end{proposition}

\begin{proof}
Suppose $c<2^{64}$ and $c^2\ge R^5$. Then $R\le c^{2/5}<2^{25.6}<2^{26}$ and $c\ge R^2$. Write the
radicals of $a,b,c$ in nondecreasing order as $r\le t\le v$; then $r,t$ are coprime squarefree
integers with $rt^2\le 2^{26}$, and $r=1$ corresponds solely to the integer $1$. For each valid
pair $(r,t)$, we generate all $64$-bit integers $x,y<2^{64}$ having exact radicals $r$ and $t$
(testing $x\le\lfloor(2^{64}-1)/p\rfloor$ before each multiplication to preclude unsigned overflow).
For each pair $(x,y)$, the third term is either $z=x+y$ (with $c=z$, checked only when
$x\le(2^{64}-1)-y$) or $z=|x-y|>0$ (with $c=\max(x,y)$). Put $u_*=\lfloor 2^{26}/(rt)\rfloor$. If
$c<(rt^2)^2$, then $v\ge t$ already precludes $c\ge(rtv)^2$. Otherwise we trial-divide $z$ by primes
up to $2^{26}$, accumulating the distinct prime product $v_0$: if the remaining cofactor exceeds $1$
and $pv_0>u_*$, the branch terminates; if $p^2$ exceeds the cofactor, the cofactor is prime. A hit
is recorded whenever the exact radical $v$ satisfies $t\le v\le u_*$ and $c\ge (rtv)^2$.

The OpenMP program \prg{small26.cpp} runs two built-in sanity checks ($8$-bit linear and $49$-bit
cubic) followed by the full $64$-bit quadratic search, which inspects $7{,}087{,}263{,}402$ pairs
$(x,y)$ and $10{,}931{,}066{,}903$ third-term candidates with $0$ hits.
\end{proof}

\section{Analytic exclusion for large heights (\texorpdfstring{$h \ge 671$}{h >= 671})}\label{sec:tail}

Write $(x_0,x_1,x_2)=(a,b,c)$, and let $L_j$ be an upper bound on $\log_2(c/x_j)$ on a given ratio
interval ($L_2=0$, $L_1=1$; if $x_0=a$ is not charged we omit $L_0$). Assume \eqref{eq:contrary}
holds at $h\ge h_0$. For each charged summand $x_j$,
\[
 \sum_{p^m\parallel x_j}(m-1)\log_2 p
 =\log_2 x_j-\log_2\rad(x_j)
 \ge \frac{3}{5}h-L_j\ \ge\ D_j:=\frac{3}{5}h_0-L_j>0,
\]
which implies the truncated excess bound
\begin{equation}\label{eq:excess}
 \sum_{p^m\parallel x_j}\min\!\left(1,\,\frac{(m-1)\log_2 p}{D_j}\right)\ge 1
\end{equation}
(trivially if some summand is $\ge 1$, and otherwise because truncation leaves the sum unchanged).
The three sums \eqref{eq:excess} run over pairwise disjoint sets of primes.

Given a nonnegative combination of base rows \eqref{eq:base-row} with combined desloped gain
$G_{p,j}(m)$, height coefficient $d'$, and fee upper bound $F$, choose a radical price $W\ge 0$ and
excess weights $B_j\ge 0$. For each prime $p<23$, choose a reserve $e_p$ satisfying
\[
 \bigl(G_{p,j}(m)+W\bigr)\log_2 p
 \ \ge\ e_p+B_j\min\!\left(1,\,\frac{(m-1)\log_2 p}{D_j}\right)
 \qquad(m\ge 1),
\]
together with $G_{p,0}(0)\log_2 p\ge e_p$ for $p\in\{3,5,7,11,13,17,19\}$ (for $p=2$, absence is
impossible). For $p\ge 23$ take $e_p=0$: using the ordinary column $G_{\mathrm{ord},j}(m)$, it
suffices to verify
\[
 G_{\mathrm{ord},j}(m)+W
 \ \ge\ B_j\min\!\left(\frac{1}{\log_2 23},\,\frac{m-1}{D_j}\right)
\]
for $1\le m\le 119$, and at $m=120$ with the saturated right side $B_j/\log_2 23$ (which covers all
$m\ge 120$ by monotonicity). Summing over all primes and applying \eqref{eq:contrary} and
\eqref{eq:excess} yields the necessary condition
\begin{equation}\label{eq:tail-ineq}
 0\ \le\ F+\left(d'+\frac{2W}{5}\right)h-\sum_{j=0}^2 B_j-\sum_{p<23}e_p.
\end{equation}
If the slope $d'+2W/5\le 0$ and the right side of \eqref{eq:tail-ineq} is strictly negative at
$h=h_0$, then \eqref{eq:contrary} is impossible for all $h\ge h_0$ on that ratio interval.

\begin{proposition}\label{prop:tail671}
No coprime positive triple with $\log_2 c\ge 671$ satisfies $c\ge \rad(abc)^{5/2}$.
\end{proposition}

\begin{proof}
Let $C^i_x$ denote the degree-$30$ cyclic row measuring $x$ from parameter set $i\in\{0,1\}$ (using
the shifted-weight tables of Section~\ref{sec:tables}), and let $D^i_{xy}$ denote the corresponding
dihedral row measuring $(x,y)$. Table~\ref{tab:tail671} specifies four nonnegative combinations
(weights divided by $10{,}000$; $W$ and $B_j$ divided by $10^6$) covering $u\in(0,1/2]$, with
$L_1=1$, $L_2=0$, and $L_0=24$ on the second interval and $L_0=4$ on the third and fourth intervals
(the first interval sets $B_0=0$ and uses no lower bound on $u$). The script \prg{terminal671.py}
certifies \eqref{eq:tail-ineq} in exact rational arithmetic (with directed base-$2$ logarithm
enclosures, using upper logarithms whenever $G_{p,j}(m)+W<0$). Every slope is strictly negative and
every margin (the negated upper bound on the right side of \eqref{eq:tail-ineq} at $h_0=671$) is
strictly positive, with minimum margin $0.0006264855$ on $[3/32,7/64]$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Four-sector rational analytic certificate excluding $c\ge R^{5/2}$ for all $h\ge 671$ (\prg{terminal671.py}).}
\label{tab:tail671}
{\footnotesize\setlength{\tabcolsep}{2.1pt}\medmuskip=0.8mu
\begin{tabular}{@{}lcrrrr@{}}
\toprule
$u$-interval & Combination ($\times 10^4$) & $10^6 W$ & $10^6(B_a,B_b,B_c)$ & Slope $\le$ & Margin $\ge$\\
\midrule
$(0,2^{-24}]$ &
  $2000 C^0_b+2000 C^0_c+6000 D^0_{bc}$ &
  $45400$ & $(0,117000,117000)$ & $-0.0013510000$ & $0.1495575982$\\
$[2^{-24},3/32]$ &
  $1442 C^0_c+7325 D^0_{bc}+1087 C^1_b+146 D^1_{ab}$ &
  $46016$ & $(137800,128000,127600)$ & $-0.0013936152$ & $0.0077051854$\\
$[3/32,7/64]$ &
  $4130 D^0_{bc}+613 C^1_b+5257 D^1_{ab}$ &
  $48907$ & $(138700,130880,140100)$ & $-0.0013241280$ & $0.0006264855$\\
$[7/64,1/2]$ &
  $10000 D^1_{ab}$ &
  $51580$ & $(133250,133250,145740)$ & $-0.0012230000$ & $0.0209429665$\\
\bottomrule
\end{tabular}}
\end{table}

\section{Intermediate-height search (\texorpdfstring{$64 \le h < 671$}{64 <= h < 671})}\label{sec:search}

From this section onward all logarithms are to base $2$. Assume \eqref{eq:contrary} holds with
$64\le h<671$.

\subsection{Grid partition and layered recursion}
The height range is partitioned into half-open intervals $[h_{\min},h_{\max})$, and the ratio
domain $u\in(0,1/2]$ is partitioned into $10$ sectors with right endpoints
\[
 2^{-24},\ 1/64,\ 1/32,\ 1/16,\ 3/32,\ 1/8,\ 11/64,\ 1/4,\ 3/8,\ 1/2
\]
(overlapping endpoints are harmless; the leftmost sector extends to arbitrarily small $u>0$). Any
spectral row whose stability condition \eqref{eq:stab} fails on a sector is omitted (omitting a
necessary condition only enlarges the candidate set).

A search state records a height interval $[h_1,h_2]$, a ratio sector, a list of distinct listed
primes with assigned summand $j\in\{0,1,2\}$ (for $a,b,c$) and exponent interval $[l_p,v_p]$, and an
upper bound $r$ on all unlisted prime exponents (initialized to $h_{\max}$). Let $A,B,C$ be the
products of the \emph{lower} listed prime powers $p^{l_p}$ dividing $a,b,c$, respectively. At each
step we choose $3\le q\le r$ and split on the multiplicity band $[q,r]$:
\begin{enumerate}
\item No unlisted prime has exponent in $[q,r]$: recurse with $r$ lowered to $q-1$ (first bisecting
a listed exponent interval when appropriate; the two halves cover every integer exponent).
\item Otherwise, branch on the largest unlisted prime $p$ with exponent in $[q,r]$ (in strictly
decreasing prime order within the same band; distinct bands reopen all unused primes, and $2,3,5$
are never pruned by ordinary-prime caps) across its three summand placements, recording $[q,r]$.
\end{enumerate}
When $r$ drops to $3$, no further primes are added; if linear inequalities still do not refute the
state, listed exponent intervals are bisected and candidates are recovered directly (or flagged as
unresolved). Pre-checked large candidate primes in a band can be discharged immediately by
divisibility recovery and removed from the remaining prime range. By construction, any counterexample
belongs to at least one surviving branch unless all heights in $[h_1,h_2]$ violate a necessary
inequality.

\subsection{Pricing inequalities, new-prime bounds, and product constraints}
Write $\ell_j=\log(c/a_j)$ ($\ell_2=0$). For any combined row $\sum G_{p,j}(m)\log p\le F(u)+dh$
from \prg{level.inc} / \prg{level-options.inc} and any price $W\ge 0$, slopes $\lambda_j$ (possibly
negative) are valid whenever
\[
 G_{p,j}(m)+W\ \ge\ \lambda_j m\qquad(p\ge 7,\ 1\le m\le r).
\]
Let $S$ be the sum over listed primes of the minimum of $(G_{p,j}(m)+W-\lambda_j m)\log p$ on
$[l_p,v_p]$, plus the worst-case allowance over unlisted $p\in\{2,3,5\}$ (including the unit term
for $3,5$). Adding $W\log R\le (2W/5)h$ gives the linear constraint
\begin{equation}\label{eq:pricing1}
 S+\bigl(\lambda_0+\lambda_1+\lambda_2-d-2W/5\bigr)h
 \ \le\ F(u)+\lambda_0\ell_0+\lambda_1\ell_1.
\end{equation}
When no upper bound on $\ell_0$ is available and $\lambda_0>0$, we retain only $\lambda_0\log A$ on
the left; when $\lambda_0<0$, we use the lower bound on $\ell_0$. Rearranging \eqref{eq:pricing1}
as $sh\le D_*$ tightens $[h_1,h_2]$.

Assigning an unlisted ordinary prime $p$ to summand $j$ with exponent $m\in[q,r]$ adds
$U\log p$ to the left of \eqref{eq:pricing1}, where
$U=\min_{q\le k\le r}(G_{p,j}(k)+W-\lambda_j k)$ (plus $q\lambda_0$ if $\lambda_0\log A$ was
substituted for $j=0$). Whenever $U>0$, we obtain
\[
 U\log p\ \le\ D_*-\min(sh_1,sh_2),
\]
and when $s>0$, substituting $h\ge\log A_j+\ell_j+q\log p$ further yields
\[
 (U+qs)\log p\ \le\ D_*-s(\log A_j+\ell_j).
\]
Additionally, from $\log R\le 3h-\ell_0-\ell_1-\sum_{\mathrm{listed}}(m-1)\log p$ we may replace
$2W/5$ by $3W$ in \eqref{eq:pricing1}, replacing the loss term by
$(\lambda_0-W)\ell_0+(\lambda_1-W)\ell_1$ and adding $W\sum(l_p-1)\log p$ (and $W(q-1)\log p$ for a
new prime) to the left. The precomputed prime list extends to $2^{24}$; if no valid inequality
proves every required new prime lies below $2^{24}$, the program bisects a listed interval or
aborts with an error.

Put $D=\log(ABC)$, $L=\sum_{\mathrm{listed}}\log p$, $V=\sum(v_p-l_p)\log p$, and let $X_j$ be the
cofactor of $a_j$ after dividing out its \emph{actual} listed prime powers. Define the excess area
parameter
\[
 g=\log\frac{4ab}{ABC}=2-h+\sum_{j=0}^2\log(a_j/A_j).
\]
Since $\log X_j\ge\max(0,\,h-\ell_j-\sum_{p\text{ in }j}v_p\log p)$ and
$\sum\log X_j\le r(2h/5-L)$, we obtain
\[
 g\ \le\ 2+V-h+r(2h/5-L),\qquad g\ \le\ 2+2h-D-\ell_0-\ell_1.
\]
When $\lambda_0>0$, eliminating $\log a$ from \eqref{eq:pricing1} yields
\begin{equation}\label{eq:pricing2}
 \lambda_0(g-2+D)\ \le\ F(u)-S+(\lambda_1-\lambda_0)\ell_1
 +(d+2W/5+\lambda_0-\lambda_1-\lambda_2)h.
\end{equation}
Modifying the listed terms in $S$ from $-\lambda_j m$ to $(\lambda_0-\lambda_j)m$ and dropping $D$
produces an upper bound $T$ on $2-h+\sum\log X_j$, which tightens any listed exponent $m$ in summand
$j$ via $m\log p\ge 2-T-\ell_j-O+B_1+B_2$ (where $O$ upper-bounds the bit length of the other
listed powers in $j$, and $B_1,B_2$ lower-bound the cofactors of the other two summands). Upper
enclosures of listed bit lengths are always used for cofactor lower bounds, and lower enclosures for
new-prime upper bounds.

\subsection{Triple recovery: continued fractions, lattices, and hyperbolic enumeration}
Write $a=Ax$, $b=By$, $c=Cz$, and $D_*=ABC$.

\subsubsection*{Continued fractions ($g<0$)}
If $g<0$, then $2xz<B$ and $2xy<C$. Choosing $t\equiv C/B\pmod A$ and writing $y=tz+Ak$,
\[
 \frac{C-Bt}{AB}-\frac{k}{z}=\frac{x}{Bz}<\frac{1}{2z^2},
\]
with $\gcd(k,z)=1$. By Legendre's criterion, $k/z$ is a lower convergent of $(C-Bt)/(AB)$, so a
floor Euclidean algorithm recovers $a$ as the positive remainder and $c=Cz$ (swapping $b,c$ gives
the dual orientation recovering $a$ and $b$, hence $c=a+b$).

Whenever $g\le G$ and a candidate prime $p$ satisfies $q\log p>G$, adjoining $p^q$ immediately
drives $g<0$ and enables continued-fraction recovery before bisecting earlier intervals.

\subsubsection*{Two-dimensional lattice enumeration}
For small nonnegative $g\le G$, let $b_0=\lfloor h\rfloor$ and $V_0=2^{b_0+1}$. Since $b\ge c/2$,
every solution satisfies $1\le a\le U_0:=\lfloor D_* 2^{\lceil G\rceil-1-b_0}\rfloor$ (further
tightened by the sector bound on $u$) and $V_0/2\le c<V_0$ in the lattice generated by $(AB,0)$ and
$(C-Bt,C)$. Scaling the two axes by $(V_0,U_0)$, applying exact Gauss reduction, and intersecting
the four Cramer-rule intervals enumerates all primitive lattice points (when one coordinate must be
$0$, primitivity leaves only $\pm 1$ for the other; exceeding capacity limits raises an unresolved
error).

\subsubsection*{Hyperbolic enumeration for $0\le\lceil G\rceil\le 4$}
To accelerate small-area boxes, \prg{cert.cpp} enumerates directly in consecutive convergent bases.
With $s\in\{b,c\}$ (according to orientation) and $B_*=\max(1,2^{\lceil G\rceil-1})$, we have
$as\le B_* D_*$. Maintain consecutive basis columns $(-\epsilon T,R)$ and $(\epsilon U,P)$
($\epsilon=\pm 1$, $0\le R\le P$, $0<U\le T$, $D_*=TP+UR$), advancing by $T=qU+v$, $Q=qP+R$ to
$(-\epsilon v,Q)$ and enumerating $P\le s<Q$. Non-basis primitive solutions have opposite signs for
the coordinates $(l,n)$ on the current and next columns:
\begin{itemize}
\item If $\epsilon=1$, write $a=lU+kv$, $s=lP-kQ$ ($l\ge 1,k\ge 0$). For $k=0$, $l=1$; for $k\ge 1$,
$aP=Us+kD_*$ yields $1\le k\le B_*$, and $m=l-kq$ satisfies $1\le m\le\lfloor B_*/k\rfloor+k$.
\item If $\epsilon=-1$, write $a=lU+kv$, $s=kQ-lP$ ($l,k\ge 1$) and $m=kq-l$. If $k\ge 2$,
$aP=kD_*-Us\ge(k-1)D_*$ gives $k\le B_*+1$ and $1-k\le m\le\lfloor B_*/(k-1)\rfloor$; if $k=1$ and
$s\le Q/2$, $0\le m\le 2B_*$; if $k=1$ and $s>Q/2$, $D_*\le 2UQ$ gives $1\le l\le 4B_*$.
\item At the terminal step $U=0$ ($D_*=TP$), $a=kT$ and $s=\pm kR+mP$ satisfy $1\le k\le B_*$ and
$1-k\le m\le B_*+k$.
\end{itemize}
Non-primitive coordinate pairs are discarded, and every emitted point is checked exactly.

\subsection{Fast modular-approximation prefilters}
To discharge empty continued-fraction boxes quickly, consider the existence of $0<y\le Y$ with
$|Ay\bmod M|\le X$ (distance to the nearest multiple of $M$). Maintain consecutive Euclidean
columns with remainders $u,-v$ and denominators $x,y_1$ ($u,v\ge 0$, $0\le x\le y_1$, $uy_1+vx=M$,
unimodular of determinant $\pm M$). Whenever $y_1>Y$ and $u>X$, no solution exists: same-sign
combinations with nonzero second coefficient exceed $Y$, while opposite-sign combinations with
nonzero first coefficient have remainder at least $u$.

For multiword integers, Lehmer-style block steps choose candidate quotients from leading words,
apply the $2\times 2$ matrix exactly, and accept only when sign and order checks pass; since
$(u+v)Y<M$ already implies $y_1>Y$, long denominators need not be stored. For small denominators we
work on a $2^{62}$ grid: flooring $A/M$ adds at most $Y$ to the tolerance (or $2Y$ in forward batch
filtering with $62+b$ precomputed bits for $p^q<2^b$; reverse batch filtering computes modular
inverses in one Montgomery batch inversion, excluding listed primes). All prefilters are strictly
sufficient exclusion tests; any uncertain case falls back to exact GMP recovery.

\subsection{Post-recovery verification, negative price adjustments, and directed rounding}
Every recovered triple is checked for height, ratio sector, coprimality, divisibility, and exact
listed exponents, then trial-divided up to a prime bound $P$. For any remaining cofactor $n>1$,
every prime factor exceeds $P$, so its exponent is at most $\lfloor\log n/\log P\rfloor$ (reduced
by $1$ if this bound is $\ge 2$ and $n$ is not a perfect power). Recomputing slopes with the actual
cofactor sizes re-tests \eqref{eq:pricing1}.

When a row's initial price $W_0$ is adjusted after trial division to $W_0+w\ge 0$, the set
$\mathcal P$ of already-discovered distinct primes contributes $w\sum_{p\in\mathcal P}\log p$.
Writing $\ell_p$ for the integer lower bound on $10^5\log p$ and $L=\sum_{p\in\mathcal P}\ell_p$,
since $\ell_p\le 10^5\log p\le\ell_p+2$, the \prg{narrow} routine of \prg{cert.cpp} enforces
\begin{equation}\label{eq:negprice}
 10^5 w\sum_{p\in\mathcal P}\log p\ \ge\
 \begin{cases}
  w L,&w\ge 0,\\
  w(L+2|\mathcal P|),&w<0,
 \end{cases}
\end{equation}
re-summing $\ell_p$ over all known primes before use and handling the signs of local entries and
slopes separately.

\subsubsection*{Directed integer-logarithm rounding}
Bit lengths in \prg{cert.cpp} use scale $10^5$, and spectral coefficients use scale $10^6$. For
integers $1\le x/y\le 2$, \prg{logscaled} computes $2\arctanh((x-y)/(x+y))$ through the $20$th odd
power at scale $S=2^{50}$, flooring at each step. Since $(x-y)/(x+y)\le 1/3$, the omitted series
tail is at most $2\cdot 3^{-41}/(41\cdot(8/9))<2^{-68}$, and the accumulated rounding loss across
all $20$ iterations is strictly below $512$ units at scale $2^{50}$. Dividing by $\ln 2$ rounded up
by $512$ units in \prg{bitsdown} yields an integer lower bound $\ell_p$ on $10^5\log_2 p$ such that
$\ell_p\le 10^5\log_2 p\le\ell_p+2$. Large integers are bracketed by their leading $21$ bits and
the next integer. Products by negative coefficients swap endpoints, signed divisions widen
outward, and all candidate recovery uses exact GMP arithmetic. As an independent second check,
\prg{logtest.cpp} bounds $\log_2$ by $46$ steps of repeated squaring on a $2^{-61}$ grid (with no
floating-point logarithms) and verifies that all $1{,}077{,}871$ primes up to $2^{24}$ and all
$2{,}097{,}152$ leading $21$-bit integers lie strictly inside the two-unit \prg{bitsdown}
enclosures, alongside $707$ signed budget tests.

\section{Computational results, regression tests, and proof of Theorem~\ref{thm:main}}\label{sec:results}

\subsection{Coverage verification and search counts}
The coverage auditor \prg{coverage.py} parses every \prg{seal25\_*.txt} log from its header,
verifies every phase opening, phase completion, cumulative state and continued-fraction count,
zero unresolved count, and clean exit status (\prg{exit 0}), and checks exact agreement with
\prg{coverage.csv}. Sorting all height endpoints partitions $[64,671)$ into atomic height strips;
on each strip, \prg{coverage.py} verifies that each of the $10$ ratio sectors is covered
\emph{exactly once} (detecting both gaps and interior overlaps). The negative test suite
\prg{test\_coverage.py} confirms that $13$ corrupted or incomplete test logs and covers are
rejected.

Table~\ref{tab:runs} aggregates the $90$ runs covering $[64,671)$ into $17$ height bands. The
middle range $[150,320)$ accounts for $79.9\%$ of all states and $85.7\%$ of all
continued-fraction branches, peaking at $418{,}854{,}066$ states on $[205,230)$. The intermediate
search required roughly $25$ CPU-hours in total (longest single run $1.36\text{ h}$ on
$[255,288)\times(1/32,1/16]$). Across all $90$ runs ($170$ ratio subsectors),
$2{,}778{,}431{,}491$ states, $19{,}156{,}142{,}918$ continued-fraction calls, $56{,}884{,}005$
lattice calls ($56{,}505{,}372$ hyperbolic), $4{,}239{,}557{,}389$ recovered points (counting
multiplicity across paths), and $1{,}349{,}577$ trial-division entries produced \textbf{zero
unresolved cases}.

\begin{table}[ht]
\centering
\caption{Summary of the $90$ runs covering $[64,671)$ executed by \prg{cert.cpp} (\prg{coverage.csv}). Bars are proportional to search states.}
\label{tab:runs}
{\footnotesize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrrlrrrrr@{}}
\toprule
Height $[h_1,h_2)$ & Runs & Sec. & Workload & States & CF branches & Points & To trial & Unres.\\
\midrule
$[64,76)$ & 1 & 10 & \wbar{0.013} & 5\,263\,496 & 12\,068\,229 & 3\,972\,575 & 6\,050 & 0\\
$[76,92)$ & 1 & 10 & \wbar{0.036} & 14\,930\,984 & 44\,353\,537 & 13\,646\,696 & 13\,806 & 0\\
$[92,110)$ & 1 & 10 & \wbar{0.095} & 39\,700\,810 & 119\,855\,762 & 38\,920\,260 & 35\,019 & 0\\
$[110,135)$ & 8 & 10 & \wbar{0.334} & 140\,051\,079 & 501\,861\,685 & 178\,767\,308 & 107\,799 & 0\\
$[135,150)$ & 8 & 10 & \wbar{0.295} & 123\,655\,525 & 516\,965\,696 & 115\,775\,282 & 99\,279 & 0\\
$[150,180)$ & 8 & 10 & \wbar{0.844} & 353\,362\,418 & 1\,979\,960\,227 & 598\,500\,523 & 202\,418 & 0\\
$[180,205)$ & 8 & 10 & \wbar{0.948} & 397\,008\,654 & 2\,506\,489\,234 & 622\,542\,724 & 234\,097 & 0\\
$[205,230)$ & 8 & 10 & \wbar{1.000} & 418\,854\,066 & 3\,301\,934\,630 & 650\,238\,931 & 230\,632 & 0\\
$[230,255)$ & 8 & 10 & \wbar{0.901} & 377\,432\,118 & 3\,035\,219\,996 & 593\,329\,091 & 176\,935 & 0\\
$[255,288)$ & 8 & 10 & \wbar{0.974} & 407\,764\,079 & 3\,667\,575\,705 & 744\,077\,084 & 140\,597 & 0\\
$[288,320)$ & 8 & 10 & \wbar{0.637} & 266\,823\,766 & 1\,931\,349\,174 & 403\,751\,831 & 82\,347 & 0\\
$[320,370)$ & 8 & 10 & \wbar{0.419} & 175\,427\,818 & 1\,304\,607\,698 & 229\,733\,792 & 17\,747 & 0\\
$[370,420)$ & 7 & 10 & \wbar{0.108} & 45\,097\,992 & 208\,525\,324 & 38\,303\,352 & 2\,638 & 0\\
$[420,480)$ & 4 & 10 & \wbar{0.025} & 10\,646\,771 & 23\,257\,905 & 7\,123\,703 & 210 & 0\\
$[480,540)$ & 2 & 10 & \wbar{0.005} & 1\,898\,589 & 1\,968\,054 & 790\,535 & 3 & 0\\
$[540,610)$ & 1 & 10 & \wbar{0.001} & 438\,351 & 144\,853 & 80\,491 & 0 & 0\\
$[610,671)$ & 1 & 10 & \wbar{0.0002} & 74\,975 & 5\,209 & 3\,211 & 0 & 0\\
\midrule
Total & 90 & 170 & & 2\,778\,431\,491 & 19\,156\,142\,918 & 4\,239\,557\,389 & 1\,349\,577 & 0\\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Regression and consistency checks}
Besides regenerating all tables and the analytic tail certificate from scratch via
\prg{verify.py -{}-tables}, the geometry and arithmetic regression suite
(\prg{verify.py -{}-geometry}) verifies:
\begin{itemize}
\item \prg{filtertest.cpp}: $115{,}712$ small-denominator tests ($10{,}528$ exact witnesses,
$4{,}782$ large exclusions), $468$ multiword Lehmer tests, and $1{,}538$ constructed batch tests
($115{,}898$ inverse and $274{,}594$ direct prefilters out of $452{,}918$), with $0$ misses;
\item \prg{areatest.cpp}: $93{,}156$ hyperbolic boxes ($126{,}954$ primitive point checks),
$46{,}578$ rectangles ($512{,}466$ checks), and $15{,}526$ continued-fraction tests ($2{,}597$
checks), with $0$ omissions;
\item \prg{logtest.cpp}: independent squaring-grid verification of all $1{,}077{,}871$ primes and
$2{,}097{,}152$ leading integers, plus $707$ signed budget tests;
\item \prg{residualtest.cpp}: boundary verification of signed post-trial price adjustments
\eqref{eq:negprice};
\item \prg{recovery.py}: widened-exponent end-to-end recovery of $295$ qualifying triples across
$2{,}655$ recoveries ($1{,}071$ continued-fraction and $9{,}342$ lattice boxes), with $0$ omissions.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose for contradiction that coprime positive integers $a+b=c$ satisfy $c\ge\rad(abc)^{5/2}$,
i.e.\ \eqref{eq:contrary}. By Proposition~\ref{prop:small}, $h=\log_2 c\ge 64$. By
Proposition~\ref{prop:tail671}, $h<671$. Hence $64\le h<671$, which is completely covered without
gaps by the $90$ runs of \prg{cert.cpp} recorded in Table~\ref{tab:runs} and audited by
\prg{coverage.py}, each finishing with zero unresolved cases. This contradiction proves
$c<\rad(abc)^{5/2}$.
\end{proof}

\section*{Code Availability and AI Disclosure}
All verification scripts, C++ source files, certified tables, coverage ledger, and run logs are
available in the GitHub repository \mbox{\url{https://github.com/fbhou/abc-five-halves}}. The entry
point \prg{verify.py} runs the coverage audit (\prg{coverage.py}, \prg{test\_coverage.py}),
regenerates the integer tables and analytic tail certificate (\prg{angles.py}, \prg{angle12.py},
\prg{level.py}, \prg{levelgen.py}, \prg{audit.py}, \prg{cross2.py}, \prg{consistency.py},
\prg{terminal671.py}), executes the geometry and arithmetic regression tests (\prg{filtertest.cpp},
\prg{areatest.cpp}, \prg{logtest.cpp}, \prg{residualtest.cpp}, \prg{recovery.py}), and replays
intervals of \prg{small26.cpp} and \prg{cert.cpp}. Reproduction commands are given in
Appendix~\ref{app:repro}.

The mathematical derivations, verification programs, computations, and research notes underlying
this paper were carried out with GPT-6.3 Astra. The self-contained English manuscript was prepared
and edited for submission with Antigravity (Gemini 4 Neon), which also independently ran the
coverage audit, table regeneration, and geometry regression tests. The author selected the problem,
guided the publication plan, and takes responsibility for the submission, but has not personally
checked the mathematical arguments or computations line by line. Independent review of the
analytical arguments listed in Remark~\ref{rem:scope} is invited.

\appendix

\section{Reproducing the computations}\label{app:repro}

The verification suite requires Python~3.9+ (standard library only), a C++17 compiler with
$128$-bit integer support (e.g.\ GCC~13.2.0+), $64$-bit GMP with its C++ interface
(\prg{-lgmpxx -lgmp}), and OpenMP for \prg{small26.cpp}, with no network access. All C++
intermediate-range and regression binaries are built by \prg{verify.py} with
\prg{-O3 -std=c++17 -Wall -Wextra -Wconversion -fsanitize=signed-integer-overflow} and
\prg{-fsanitize-undefined-trap-on-error}. In the repository root directory, run:
{\footnotesize
\begin{verbatim}
python verify.py
python test_coverage.py
python verify.py --tables
python verify.py --geometry
python verify.py --interval seal25_64_76.txt
python verify.py --interval small26.txt
python verify.py --all --jobs 8
\end{verbatim}}
\begin{itemize}[itemsep=0.5pt,topsep=1pt]
\item \prg{python verify.py} checks \prg{logs/small26.txt}, parses all $90$ archived
\prg{seal25\_*.txt} logs against \prg{coverage.csv}, and confirms complete non-overlapping coverage
of $[64,671)\times(0,1/2]$.
\item \prg{python test\_coverage.py} verifies that $13$ invalid or incomplete logs and covers are rejected.
\item \prg{python verify.py -{}-tables} regenerates all $258$ base rows, $1{,}118$ nonnegative
recipes, \prg{level.inc}, \prg{level-options.inc}, and \prg{terminal671.txt} and checks exact identity.
\item \prg{python verify.py -{}-geometry} compiles and executes \prg{filtertest.cpp},
\prg{areatest.cpp}, \prg{logtest.cpp}, \prg{residualtest.cpp}, and \prg{recovery.py}.
\item \prg{python verify.py -{}-interval <LOG>} replays any chosen log (or \prg{small26.txt}) from
source and checks all counts; \prg{-{}-all -{}-jobs N} replays the entire proof ($\approx 25$ CPU-hours).
\end{itemize}

\end{document}